\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Complete Fairness for Finite Two-Party Functionalities},pdfauthor={Guy Zyskind}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}

\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}

\title{\bfseries\fontsize{17}{20}\selectfont Complete Fairness for Finite\\[2pt] Two-Party Functionalities}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\vspace{0.25em}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
Which finite two-party computations admit complete fairness against a
malicious party? We give a decidable characterization for fixed rational
joint output laws, allowing different outputs to the two parties.
A local score assigns a number to an input and the output received on
that input. Call a score centered if its mean under a uniform local
input vanishes for every input of the other party. Full security is
possible exactly when every pair of centered scores has zero
correlation under independent uniform inputs. Necessity is
unconditional in the ordered-message model. Sufficiency assumes
malicious-secure oblivious transfer.

For deterministic functions the test is the obstruction of Daza and
Makriyannis. We prove its converse by constructing two families of
substitute inputs from a single matrix decomposition. They permit a
correlation between consecutive backup outputs that compensates for
a party's decision to stop after seeing its answer. The construction
gives a fully secure protocol for the asymmetric five-by-five example
left open by Daza and Makriyannis.

For polynomial-size deterministic tables we give a quantitative
criterion for efficient full security. Two Boolean families show
that testing the members as fixed functions can give the wrong
answer in either direction.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
The author directed a research project with OpenAI's Codex on open
problems in secure computation. He selected the fairness question for
a full treatment and asked for checks against the closest prior work,
independent examination of the security proof and formal verification
before publication.

OpenAI's GPT-6.3 Astra developed the fixed and approximate
matrix criteria, the protocol with correlated backups and the
two Boolean families. Separate Codex agents examined both
simulations and formalized the fixed-table games and error bounds
in Lean. Codex wrote the manuscript, checked the examples and
derived the growing-domain score formulation using singular vectors.
Codex formalized the family criterion, the stopping and release
estimates, and the conditional security reduction.

\clearpage
\pagenumbering{arabic}
\section{Introduction}

Two parties want to compute a function in such a way that neither can
learn its answer and then prevent the other from obtaining an answer.
For example, they may have different decisions to learn from the same
private data. A malicious party can always change its own input. Full
security requires it to make this choice before learning anything
about the other input and to live with both consequences of that
choice. Can one decide, from the table of the computation, whether
this is possible?

Cleve's impossibility result for coin flipping \cite{Cleve} rules out
a general solution. Gordon, Hazay, Katz and Lindell \cite{GHKL}
showed that nontrivial functions can nevertheless have fully secure
protocols. Asharov, Beimel, Makriyannis and Omri \cite{ABMO}
characterized functions with a common Boolean output. For general
finite deterministic functions Daza and Makriyannis \cite{DM}
gave a necessary condition and a construction requiring a further
auxiliary protocol. Their Section~6 exhibits a pair of Boolean
output tables for which the obstruction vanishes and the construction
does not decide feasibility.

We give a converse for the general obstruction. The criterion extends
to randomized functionalities, where even the two marginal laws
together need not determine feasibility. Our assumption for the
positive direction is the availability of string oblivious transfer
with security against a static malicious party. We use it only to
prepare private data with abort. All subsequent communication
consists of ordered, authenticated releases.

\pa{The test}
Consider a fixed table on nonempty finite sets $X,Y$ of inputs. At
$(x,y)$ it specifies a rational distribution on a pair $(A,B)$
of finite outputs. A local score for Alice is a real function $k(x,A)$.
It is centered if
\[
  \sum_{x\in X}\E[k(x,A)\mid x,y]=0 \quad\text{for every }y.
\]
Define centered scores $h(y,B)$ for Bob by interchanging the parties.
Use independent uniform inputs in the next display.
\begin{theorem}\label{thm:main}
In the stand-alone model of Section~\ref{sec:model}, full security
implies
\begin{equation}\label{eq:test}
       \E[k(x,A)h(y,B)]=0
       \quad\text{for all centered } k,h .
\end{equation}
Conversely, under malicious-secure string oblivious transfer, every
table satisfying \eqref{eq:test} has a fully secure protocol.
The test and a rational description of the release distributions
can be computed by linear algebra over the rationals.
\end{theorem}

The uniform prior is a device for stating and checking the criterion.
Security will hold for every pair of inputs. As a simple check, with
a single input on each side the criterion says that the outputs are
independent. Taking centered indicators recovers each entry of the
joint law minus the product of its marginals. Thus two independent
fair coins and one shared fair coin give different answers to the test.

\pa{Growing domains}
Theorem~\ref{thm:growth} extends the test to uniformly listed
polynomial-size tables with inverse-polynomial positive reference
marginals. This includes every deterministic table of that size.
The correlation of bounded scores must be at most polynomial in
the security parameter times their centering defects, up to
negligible error. Two Boolean families separate this requirement
from exact feasibility of each individual table.

\pa{Idea of the proof}
Suppose Bob sends first in each round. A hidden special round
introduces the true answers. If Alice stops as soon as she receives
hers, Bob keeps his previous backup. On earlier rounds we couple
Alice's new backup to Bob's \emph{previous} one. This lets an ideal
simulator explain the distribution resulting from a refusal by
submitting a random input depending only on Alice's local observation.
Bob's simulator needs a second explanation for the same coupling.
It must explain Alice's backup by a random column selected from a
label Bob already knows.

The apparent difficulty is positivity. A linear decomposition gives
signed measures for the two explanations. We center both perturbations,
start at strictly positive uniform-substitution measures and scale the
perturbations together. The scale determines the odds of the special
round. The resulting equality concerns the sum over two possible
causes of the current observation. Requiring equality conditional on
the special round would rule out the compensation we need.

\pa{Relation to earlier work}
Our impossibility proof uses the stopping idea of \cite{Cleve}.
For deterministic functions the resulting condition is precisely
the absence of semi-balance in \cite[Theorem~3.5]{DM}.
We give the change of coordinates below. We use a hidden round as
in \cite{GHKL,ABMO,DM}. The extra freedom is a coupling that works
in \emph{both} directions for every table passing the test. This
removes the auxiliary feasibility hypothesis in the construction
of \cite[Theorem~4.1]{DM}. The more recent analysis of special-round
protocols in \cite[Section~5.2]{ASO} concerns a restricted Boolean
setting. Here the two outputs may be different, randomized and
arbitrarily correlated.

\section{Model and notation}\label{sec:model}

We work in the plain stand-alone model with a security parameter
$\lambda$, independent private tapes and ordered synchronous sends.
The schedule has a public polynomial bound. Parties detect silence.
One may pad unused slots and use a fixed order for slots where only
one party has something to say. In particular the parties have no
primitive for simultaneous exchange. In an honest execution the
statistical distance from the specified joint output law is negligible.

A static malicious adversary controls at most one party. We use the
full-security convention of \cite[Definitions~2.1--2.2]{GHKL}.
For each efficient real adversary there is an efficient ideal
simulator. The simulator has the corrupt input and auxiliary data.
It submits one legal input without information from the functionality
about the honest input. The functionality samples the joint law
on the submitted inputs and delivers both answers irrevocably.
The simulator receives only its own answer. It can produce any
corrupt output. The distributions of this output together with the
honest output must be computationally indistinguishable for every
input pair and auxiliary string. The adversary may output its entire
view. We allow nonuniform efficient tests and require one simulator
over all honest inputs. In the necessity proof we choose auxiliary
data independent of the fresh honest input.

The oblivious transfer assumption uses the corresponding stand-alone
security with abort, auxiliary inputs, fresh private coins and strict
polynomial simulation. The ordinary communication in its implementation
also uses ordered sends. We detail the reduction in
Section~\ref{sec:implementation}. No oblivious transfer oracle or
correlated setup is supplied to the parties in the lower bound.

\pa{Local indices}
Keep one index $i=(x,a)$ for every label $a$ attainable at Alice
input $x$ for some $y$, and similarly $j=(y,b)$ for Bob. Write
$I_x,J_y$ for these blocks, $I,J_0$ for their disjoint unions, and
\[
 N_{ij}=\Pr[A=a,B=b\mid x,y],\qquad
 C_{iy}=\sum_{j\in J_y} N_{ij},\qquad
 D_{xj}=\sum_{i\in I_x} N_{ij}.
\]
Rows of $N$ belong to Alice. Let $L_{xi}=\one_{i\in I_x}$ and
$W_{jy}=\one_{j\in J_y}$. With the all-ones column $e$ on $X$
and row $f$ on $Y$,
\begin{equation}\label{eq:blocks}
 LN=D,\qquad NW=C,\qquad LC=DW=ef .
\end{equation}
Thus \eqref{eq:test} says
\begin{equation}\label{eq:lin}
            kC=0,\quad Dh=0\quad\Longrightarrow\quad kNh=0 .
\end{equation}
It suffices to test pairs of rational nullspace basis vectors.

\pa{Semi-balance}
For comparison with \cite{DM}, pad missing labels by zero probabilities
and fix a reference label on each side. Subtract the reference score
at each local input from all scores at that input. The new scores
$\tilde k,\tilde h$ vanish on the reference labels and satisfy
$\tilde k C=\delta_1 f$, $D\tilde h=e\delta_2$ for constants
$\delta_1,\delta_2$. By \eqref{eq:blocks},
$\tilde k N\tilde h=kNh+\delta_1\delta_2$. Conversely subtract any
input offsets summing to $\delta_1,\delta_2$, respectively.
This recovers centered scores and subtracts exactly
$\delta_1\delta_2$ from the pairing. For deterministic tables
the nonreference blocks are the indicator matrices in
\cite[Theorem~3.5]{DM}. Their strict inequality is failure of
\eqref{eq:lin}.

\section{A quantitative stopping bound}\label{sec:lower}

Suppose \eqref{eq:lin} fails. Clear denominators in rational witnesses
and divide by sufficiently large powers of two. We obtain dyadic
scores of absolute value at most one with $kNh\ne0$. Give failure
or an unrecognized output score zero.

Run both honest algorithms with independent uniform inputs and
independent complete tapes. After the first $t$ slots let $a_t,b_t$
be the respective scores if each party separately runs its own
algorithm to completion with no further incoming messages. The two
continuations need not agree. At an Alice send, $a_{t+1}=a_t$,
since Alice's local continuation already includes that send. At
a Bob send, $b_{t+1}=b_t$. This is where ordered communication enters.

\begin{lemma}\label{lem:stop}
For $m$ slots there are four randomized stopping strategies and two
immediate stops with the following property. Suppose the magnitude
of the expected honest score against each is at most $\eta$, and
honest execution changes the expected product of the prescribed
scores by at most $\delta$. Then
\[
           \frac{|kNh|}{|X|\,|Y|}\le \delta+8m\eta+\eta^2 .
\]
\end{lemma}

\begin{proof}
If $m>0$, corrupt Alice and choose $t$ uniformly in
$\{0,\ldots,m-1\}$. Behave honestly through the first $t$ slots.
If the next slot is Alice's, compute $a_t$ on a copy of her local
state with her complete tape. Send the honest message with probability
$(1+a_t)/2$ and otherwise stay silent. In either case send nothing
further. Compare with the strategy using probability $1/2$.
At a Bob slot both strategies simply stop. The difference of the
expected Bob scores equals
\[
 \frac{1}{2m}\sum_{t:\,\text{Alice sends}}
                   \E[a_t(b_{t+1}-b_t)] .
\]
Indeed the chosen message and the continuation score use the same
tape as the coupled honest execution up to the choice to send.
The fresh coin used to decide is separate. The difference has
magnitude at most $2\eta$. Bob's two strategies give the same
bound for the complementary sum with the roles reversed. At each
slot the corresponding summand is $\E[a_{t+1}b_{t+1}-a_tb_t]$.
Thus $|\E[a_mb_m]-\E[a_0b_0]|\le 8m\eta$, also when $m=0$.

The initial scores are independent. Each has the distribution of an
honest score against immediate silence, so
$|\E[a_0b_0]|\le\eta^2$. The prescribed expectation is
$kNh/(|X|\,|Y|)$. Apply the correctness bound.
\end{proof}

Every substitute in the ideal experiment is independent of the
privately drawn honest input. Centering makes the expected honest
score zero even after averaging over substitutes. A test that accepts
with probability one half plus half the honest score transfers this
bound to the real world up to a negligible term. Formally one uses
the finite family of tests indexed by the honest input and then
averages the comparisons. The simulator is the same in each.
The corrupt party can sample its own input internally. Uniform
choices from sets of non-power-of-two size may be approximated
with negligible loss in strict polynomial time. Since the number
of strategies is fixed, $\eta$ can be taken negligible for all of
them. Correctness gives negligible $\delta$ as the scores are bounded.
The positive left side in Lemma~\ref{lem:stop} is constant. This proves
necessity.

\section{Constructing the two substitute laws}\label{sec:algebra}

Write $u$ for the uniform row on $X$ and $v$ for the uniform column
on $Y$. Put $p=Cv$, $q=uD$. On their respective blocks these are
the output laws against a uniform substitute. Every coordinate is
positive by our choice of indices. Write $p_x,q_y$ for restrictions
to the corresponding blocks. Define $Q_{yj}=W_{jy}q_j$, so
$QW=I$ and $fQ=q$. In particular $(CQ)_{ij}=C_{iy}q_j$.

\begin{lemma}\label{lem:release}
Condition \eqref{eq:lin} holds if and only if there exist a rational
$r>0$, distributions $\alpha_j$ on $Y$ and $\beta_i$ on $X$,
and a distribution $M_{xy}$ on each $I_x\times J_y$ with marginals
$p_x,q_y$ such that
\begin{align}
 M_{ij}&=q_j(C\alpha_j)_i, \label{eq:bob}\\
 M_{ij}+rC_{iy}q_j&=rN_{ij}+p_i(\beta_iD)_j . \label{eq:alice}
\end{align}
Here $\alpha_j$ depends on $j$ alone and $\beta_i$ on $i$ alone.
\end{lemma}
\begin{proof}
First, \eqref{eq:lin} is equivalent to a decomposition $N=CS+RD$.
Indeed take rational inner inverses $U,V$ with $CUC=C$, $DVD=D$,
obtained by ordinary elimination. Each row of $I-CU$ and each
column of $I-VD$ satisfies the respective centering constraint.
Thus $(I-CU)N(I-VD)=0$. Take $S=UN$, $R=(I-CU)NV$.
The reverse implication follows on multiplying by $k,h$.

Next normalize this decomposition. Put
\[
 T=S-SWQ,\qquad Z=R-Reu.
\]
Then $TW=0$, $Ze=0$ and $CT+ZD=N-CQ$ since
$CSW+Ref=C$. Multiplying on the left by $uL$ gives
$fT+uLZD=0$. The two final corrections
\[
 G=T-vfT,\qquad K=Z-puLZ
\]
therefore give
\begin{equation}\label{eq:normal}
        N-CQ=CG+KD,\qquad fG=0,\quad GW=0,\quad Ke=0 .
\end{equation}
Set
\[
                  H=vq+rG,\qquad J=pu-rK .
\]
The two unperturbed matrices have strictly positive entries. For
example choose the minimum of one and half the ratios of baseline
entry to absolute nonzero perturbation coefficient. This single
rational $r>0$ makes both matrices positive.
We have $fH=q$, $HW=vf$, $Je=p$. Take
$\alpha_j=H_{\cdot j}/q_j$, $\beta_i=J_{i\cdot}/p_i$ and $M=CH$.
The block sums $MW=pf$ and $LM=eq$ give the marginals.
Equation~\eqref{eq:normal} gives $M+rCQ=rN+JD$.

Conversely define $H,J$ from the proposed distributions by multiplying
by $q_j,p_i$, respectively. Then $rN=C(H+rQ)-JD$, the required
decomposition after division by $r$.
\end{proof}

For fixed inputs the first equation explains Alice's retained label
given an earlier Bob label. The second accounts for a refusal by
Alice, at relative odds $r$ that she has just obtained her true label.
The two equations constrain the same $M$. Neither party needs to
know the other input to sample its substitute.

\section{The release protocol}\label{sec:protocol}

First consider an ideal private preparation and authentic releases.
After receiving its private preparation data a party can withhold its
next prescribed release. It cannot replace it by another valid one.
Section~\ref{sec:implementation} implements this interface and accounts
for everything a party sees. Until then it suffices to specify the
labels, the order in which they are seen and the outputs on refusal.

Let $s=r/(1+r)$ and choose $d=\ceil{\lambda/s}$. After both inputs
have been fixed, independently mark each round with probability $s$
until the first mark. Write $\tau$ for its index, or $d+1$ if
there is no mark. Prepare labels as follows.
\begin{enumerate}
\item Draw $A_0$ independently from $p_x$.
\item For $1\le t<\tau$ draw $(A_t,B_{t-1})$ independently with
law $M_{xy}$. Draw $B_{\tau-1}$ independently from $q_y$.
\item If $\tau\le d$, draw \emph{one} pair $(A,B)$ from the
prescribed law at $x,y$, independently of the preceding draws.
Set $(A_t,B_t)=(A,B)$ for all $\tau\le t\le d$.
\end{enumerate}
The initial private backups are $A_0,B_0$. In round $t$ Bob first
releases $A_t$ to Alice. Alice then releases $B_t$ to Bob. A party
retains its newest valid label. On refusal it outputs this backup
and sends nothing further. At the end each outputs its last label.
The probability of failure to reach a true pair in an honest
execution is
\[
                   (1-s)^d=(1+r)^{-d}\le e^{-\lambda}.
\]

\pa{The offset}
For example, when $\tau=3$, the independent draws before the true
pair are
\[
             A_0,\quad(A_1,B_0),\quad(A_2,B_1),\quad B_2 .
\]
If Bob refuses to release $A_3$, Alice keeps $A_2$. Its partner in
the preparation is $B_1$, even though Bob has already seen $B_2$.
This distinction is essential to his simulation.

\subsection{A malicious Alice}

Let $x$ be the legal input used by the adversary in preparation.
The simulator supplies $A_0$ locally. While no previous mark has
occurred, it privately tosses the next marking coin.
On a mark it submits $x$ to the ideal functionality \emph{before}
showing Alice her returned label. Thereafter it reuses that answer.
On an unmarked round it shows Alice a fresh sample from $p_x$.
If Alice refuses the release after such a sample $a$, the simulator
submits a row drawn from $\beta_{(x,a)}$. If the last unmarked
round finishes with a valid release and there was no earlier mark,
it submits a uniform row.

To verify the simulation fix the corrupt tape and any independent
information supplied at preparation. Consider an arbitrary surviving
history with all earlier rounds unmarked. Alice's earlier labels have
the same product law for every remaining mark position. Neither her
decisions nor those labels give information about the next marking
coin. For a current observation $i=(x,a)$ and Bob's output $j=(y,b)$
on refusal, the real and ideal masses, before multiplying by the
decision to refuse and scaled by $1+r$, are respectively
\[
           rC_{iy}q_j+M_{ij},\qquad rN_{ij}+p_i(\beta_iD)_j .
\]
Equation~\eqref{eq:alice} equates them. A rule depending on the
entire history including $a$ multiplies both sides by the same
factor. This comparison also covers a rule ignoring $a$. Only
the sum over the two hidden branches is equated.

On a valid marked release both worlds use the same true pair in
the joint experiment. Subsequent observations and Bob's retained
answer therefore agree for every continuation. On a valid unmarked
release the old Bob label is discarded. The future draws are
independent, with the next unobserved backup distributed as specified
by the remaining procedure. Induction on the remaining rounds gives
equality for every test of the complete history and the honest
output. The endpoint on exhaustion uses the independent $B_d$
with law $q_y$, exactly the uniform substitute.

\subsection{A malicious Bob}

Let $y$ be Bob's submitted column. The simulator first supplies a
sample $B_0$ from $q_y$. At round $t$ it waits for Bob's release
before submitting the true input on a mark. If he refuses and there
has been no earlier mark, submit a uniform column for $t=1$ and
otherwise draw a column from $\alpha_{(y,B_{t-2})}$. On a valid
marked release submit $y$ and show the returned label for the rest
of the protocol. On a valid unmarked release show a fresh sample
from $q_y$. On all-unmarked exhaustion submit a column drawn from
$\alpha_{(y,B_{d-1})}$.

Indeed, before the first valid marked release Bob's observed labels
have the independent law $q_y$ for every compatible future mark
position. At the first refusal Alice keeps an independent $A_0$
if $t=1$. For $t>1$ her backup $A_{t-1}$ is paired with $B_{t-2}$.
Given all Bob's observations its conditional law at label $i$ is
\[
                  M_{ij}/q_j=(C\alpha_j)_i,
                 \qquad j=(y,B_{t-2}) .
\]
The newer $B_{t-1}$ is independent of this pair, including when
$t$ is the marked round. Selection by a refusal rule based on these
observations preserves the identity. On exhaustion $A_d$ is paired
with $B_{d-1}$ and $B_d$ is independent. After a valid marked
release Alice already has her true answer and the actual joint
law supplies both the honest output and Bob's entire further
label sequence. This proves equality for arbitrary tests also in
this direction.

\section{Implementing private preparation and release}\label{sec:implementation}

\pa{Private preparation with abort}
Use one private randomized computation with abort to distribute the
initial backups and the material below for all $2d$ sends. Inputs
outside the domain are mapped to a fixed legal input. The corrupt
party can prevent delivery to the honest party, including after
seeing its own package. Fix a public boundary between preparation
and the first release. If preparation fails, the honest party
sends nothing further and outputs a fresh draw from $p_x$ or $q_y$
as appropriate. The simulator submits a uniform substitute on
this event. This works even for selective refusal after inspecting
the whole package, since the fallback draw is independent of the
package. The simulator uses the legal input actually submitted
to preparation for all the rules in Section~\ref{sec:protocol}.

\pa{Packets}
For each direction fix a common padded binary encoding of the
output alphabet. In a slot with encoded label $z$, choose a uniform
pad $w$ of that length and a table of independent uniform
$\lambda$-bit strings $T_c$, one per possible ciphertext. Give
the sender $(c,T_c)$ where $c=z\oplus w$, and give the receiver
$(w,(T_a)_a)$. Use independent randomness for every slot.
The sender releases its packet. The receiver accepts only one
well-formed packet in the slot, with a correct tag and legal
decoding. Failure, including silence, ends participation immediately
with the previous backup. There are no retries.

Compare to a game that rejects every change to the prescribed
packet. A changed tag on the same ciphertext always fails. At the
first attempt to use a different ciphertext its table entry is
still uniformly random even given the sender's information and
choice. The rejection game stops there. Coupling to this point
bounds the probability of any discrepancy by $2^{-\lambda}$,
with no factor for the number of slots.

\pa{The entire view}
For a fixed label the sender's packet is uniform, and the receiver's
material has the same distribution for all labels. With one corruption
the entire collection of its slot material is therefore independent
of the label schedule. The simulator can produce all of it before
any release. The initial backup is supplied separately from its
known local law. On an incoming release the wire string is a
deterministic function of the label and the receiver material.

Fix the corrupt tape, auxiliary state and slot material. A decision
to change or withhold a packet in the rejection game is now a rule
on the observed labels and the history they determine. The final
test, including all further local computation after refusal, is a
function of that history and the honest output. Preparation may
itself select which histories continue, using the initial backup
and the fixed material. The comparisons above hold with these
decisions included. In particular conditioning on $B_0$ in Bob's
simulation uses its identical marginal $q_y$ for every mark position.
Averaging over the fixed data proves the asserted joint comparison.
No honest party needs to use private preparation state other than
its package in a successful release phase.

\pa{Sampling}
Every distribution used for the labels or a substitute has a fixed
common denominator $a$ after clearing fractions. Use
$\ceil{\log_2 a}$ uniform bits per trial. Assign the first $a$
integers to the atoms according to their multiplicities and reject
the rest. Conditional on acceptance the distribution is exact.
Stop after $m$ trials and use a fixed legal value on failure. The
probability of reaching this exception is at most $2^{-m}$.
Unused blocks may be supplied and ignored, giving a fixed size circuit.

One marking trial and one pair draw per round, with the independent
initial and unpaired draws, suffice for preparation. On a marked
round draw the true pair and retain it. The number of distribution
calls is at most $2d+2$. Couple the bounded samplers to the rational
ones before conditioning on any observations. Including the possible
fallback and the simulator, $(4d+5)2^{-m}$ bounds the distinguishing
loss. Taking $m=\lambda$ gives negligible loss and strict polynomial
time. Honest correctness incurs at most $(2d+2)2^{-m}+(1+r)^{-d}$
in the preparation hybrid.

\pa{Cryptographic reduction}
For clarity, one may implement the randomized preparation by a
deterministic two-output circuit. Each party supplies a seed in
addition to its input. Use their bitwise exclusive-or for all the
circuit's random bits. In the ideal circuit the hidden honest seed
is uniform conditional on the substituted input and seed, which
are fixed before corrupt delivery. The corrupt party can then block
honest delivery. This is precisely the interface used above.

We use the malicious circuit construction of Ishai, Prabhakaran
and Sahai \cite[Section~2 and Theorem~2]{IPS} in the OT hybrid,
with the two-party abort convention. In applying their reduction
for a batch of transfers one first binds the batch through the
random transfers and the subsequent corrections as in \cite{IPS}.
The independent transfers can be scheduled serially on fresh tapes.
Simply allowing new live choices after each output of a desired
batch would change its interface. Fix the order of ordinary
messages, the slot timeouts and the end of each subprotocol.
Sequential composition with auxiliary inputs
\cite[Theorem~6.3]{Lindell} permits the stand-alone implementations
of the transfers. This use requires no concurrent implementation
of the OT assumption.

Finally apply the single preparation replacement
\cite[Proposition~1]{GHKL}. Let the subprotocol adversary output
its entire state at the public boundary. Continuing the adversary
and the honest release algorithm from this state and the honest
package or failure is efficient joint postprocessing. The preparation
simulator may use the corrupt package in producing its state and
in deciding delivery. Our simulator can supply that package and
handle the decision as above. The ideal fair submission is never
rewound. Each replacement has negligible distinguishing cost and
there are polynomially many. In the all-honest execution the circuit
implementation uses its ordinary correctness guarantee. This
completes the proof of Theorem~\ref{thm:main}.

\section{The candidate of Daza and Makriyannis}

The two Boolean output matrices from \cite[Section~6]{DM} are
\[
 A=\begin{pmatrix}
 1&1&1&1&0\\0&1&0&1&1\\1&1&1&1&1\\0&0&1&0&1\\1&0&0&0&1
 \end{pmatrix},\qquad
 B=\begin{pmatrix}
 1&1&0&0&0\\1&0&0&0&1\\1&0&0&1&0\\0&0&1&1&1\\0&1&0&1&0
 \end{pmatrix}.
\]
Their construction left this example as a possible separation
between fairness without privacy and full security. The following
certificate gives full security with marking probability $1/11$.

Use indices starting at one. Let $P$ be $A$ with its row means
subtracted, and $R$ be $B$ with its column means subtracted.
With $\circ$ denoting entrywise product, direct multiplication gives
\begin{align*}
 P\circ R &= Pg+\ell R,\\
 g&=\tfrac1{20}(-3,0,5,0,-2)^{\mathsf T}(1,1,0,1,1),\\
 100\ell&=\begin{pmatrix}
 -4&26&-24&-4&6\\-8&22&-28&12&2\\0&0&0&0&0\\
 58&-27&-22&48&-57\\-2&-7&-2&8&3
 \end{pmatrix}.
\end{align*}
For a retained label $i=(x,a)$ or $j=(y,b)$ write
$\sigma_a=2a-1$, $\sigma_b=2b-1$. Take $r=1/10$ and
\[
 \alpha_j(w)=\tfrac15+\frac{r\sigma_b g_{wy}}{q_j},
 \qquad
 \beta_i(z)=\tfrac{11}{50}-r\one_{z=x}
                    -\frac{r\sigma_a\ell_{xz}}{p_i}.
\]
The columns of $g$ and rows of $\ell$ sum to zero. Substitution of
the row and column frequencies gives nonnegative entries in both
laws. In row three the absent label zero is omitted. To check the
identities, put $M_{ij}=q_j(C\alpha_j)_i$. Expanding the indicator
of Alice's label as $p_i+\sigma_aP_{xy}$ gives
$M_{ij}=p_iq_j+r\sigma_a\sigma_b(Pg)_{xy}$.
The correction sums to zero in both label directions, also on
row three since $P$ vanishes there. Expanding Bob's indicator
as $q_j+\sigma_bR_{xy}$, equation~\eqref{eq:alice} reduces to
$P\circ R=Pg+\ell R$. Lemma~\ref{lem:release} applies.

At the first row and column, $p_x(1)=4/5$ and $q_y(1)=3/5$.
Alice observes a dummy one paired with a Bob one with probability
$49/100$, and with a Bob zero with probability $31/100$.
The product law would give $48/100$ in the first cell. The small
difference is exactly what the stopping comparison uses.

\section{Growing tables}\label{sec:growth}
Testing each table as a fixed task can give the wrong answer in
both directions. The issue is how much correlation remains when
the scores are only approximately centered. We give a quantitative
criterion for polynomial-size domains, a question raised for Boolean
functions in \cite[Section~6]{ABMO}.

Suppose the entire table, including the rational probabilities,
can be listed uniformly in time polynomial in the security parameter
$\lambda$. Use the model of Section~\ref{sec:model} at each $\lambda$,
with one protocol and polynomial bounds for the family. Write $k$
as a row and $h$ as a column as in \eqref{eq:lin}.

\begin{theorem}\label{thm:growth}
For deterministic tables the following condition is necessary for
full security and, under the OT assumption of Theorem~\ref{thm:main},
sufficient. There are a polynomial $P$ and a negligible nonnegative
function $\eta$ such that, simultaneously for all Euclidean unit
scores at each $\lambda$,
\begin{equation}\label{eq:bounded}
 |kNh|\le P(\lambda)\big(\|kC\|_2+\|Dh\|_2\big)+\eta(\lambda).
\end{equation}
The same result holds for randomized tables when the positive
coordinates of $p=Cv$ and $q=uD$ have a common inverse-polynomial
lower bound.
\end{theorem}

\begin{proof}
\pa{Necessity}
Apply Lemma~\ref{lem:stop} without requiring exact centering.
In the ideal experiment the expected honest Alice score against
any substitute has magnitude at most $\|kC\|_\infty/|X|$.
The corresponding bound for Bob is $\|Dh\|_\infty/|Y|$.
The adversary and test can use dyadic versions of the scores with
$\lambda$ fractional bits, rounded toward zero. The entries lie
in $[-1,1]$, and the descriptions have polynomial length.

For clarity about uniformity of the error, the stopping algorithms
are fixed machines receiving the score descriptions as auxiliary
data independent of the sampled inputs. Their ideal simulators
are common over the honest input. A nonnegligible discrepancy
along any sequence of descriptions would yield a distinguishing
test using those descriptions and the honest input as labels.
Equivalently choose a worst input for each security level and use
the corresponding nonuniform test. Thus there is a negligible
bound common to all the rounded scores and the six strategies.
Rounding the entries changes the prescribed product expectation
and the ideal score bounds by $O(2^{-\lambda})$. Honest correctness
has negligible error uniformly in the inputs. In Lemma~\ref{lem:stop}
one can cap the honest score bound at one, so its square is no
larger than the bound itself. Multiplying by $|X|\,|Y|$ and absorbing
all polynomial factors proves \eqref{eq:bounded}. This argument
requires no lower bound on positive probabilities.

\pa{Decomposition}
Condition~\eqref{eq:bounded} is equivalent to
\begin{equation}\label{eq:approx}
 N=CS+RD+Z,\qquad
 \|S\|_F+\|R\|_F\le\operatorname{poly}(\lambda),\qquad
 \|Z\|_F\le\operatorname{negl}(\lambda),
\end{equation}
where $\|\cdot\|_F$ denotes the Frobenius norm. One implication
is Cauchy--Schwarz. For the other take complete orthonormal bases
of left singular vectors $a_i$ of $C$ and right singular vectors
$b_j$ of $D$, including the zero singular spaces. Set
$c_i=\|C^\top a_i\|_2$ and $d_j=\|D b_j\|_2$. Clip each
$a_i^\top N b_j$ to the interval of radius $P(c_i+d_j)$ about zero.
The difference contributes at most $\eta$ per entry to $Z$ in
these bases. If both singular values vanish, the clipped value
is zero. Otherwise assign a clipped value $w$ to $CS$ when
$c_i\ge d_j$, adding
\[
 (w/c_i)(C^\top a_i/c_i)b_j^\top
\]
to $S$. This contributes $w a_i b_j^\top$ to $CS$. For $d_j>c_i$
add $(w/d_j)a_i(D b_j/d_j)^\top$ to $R$. Each added matrix has
norm at most $2P$. There are polynomially many entries.

\pa{Uniform recovery}
Hardwire any integer polynomial bounding the absolute values of
the coefficients in some witnesses to \eqref{eq:approx}. Subject to
these bounds minimize the maximum absolute entry of $N-CS-RD$
by rational linear programming \cite{LP}. This takes polynomial
time and produces polynomial-bit rational solutions. The optimum
is negligible by comparison with the witnesses. Polynomial
dimensions give \eqref{eq:approx} for the computed matrices. This
argument is existential in the polynomial bound and does not
decide from a table generator whether such a bound exists.

\pa{Approximate release}
Let $\Pi_A$ subtract, in each Alice block of a column, its mass
times $p_x$. Let right multiplication by $\Pi_B$ similarly subtract
each Bob block mass times $q_y$ from a row. Put
\[
 G=(I-vf)S\Pi_B,\qquad K=\Pi_A R(I-eu),\qquad
 Z'=\Pi_A Z\Pi_B .
\]
Indeed $\Pi_A C=C(I-vf)$ and $D\Pi_B=(I-eu)D$. Hence
\[
 N_{ij}-C_{iy}q_j-p_iD_{xj}+p_iq_j
       =(CG+KD+Z')_{ij}.
\]
All projections have polynomial norm. Both $CG$ and $KD$
have zero block marginals. For $i=(x,a)$ and $j=(y,b)$ set
\[
 \alpha_j=v+rG_{\cdot j}/q_j,\qquad
 \beta_i=u-r(K_{i\cdot}/p_i+e_x^\top-u),
\]
where $e_x^\top$ is the unit row at $x$. The directions have
mass zero. For deterministic tables $p_i\ge1/|Y|$ and
$q_j\ge1/|X|$. More generally the stated floor suffices.
Let $B\ge1$ be the largest absolute direction entry or one,
whichever is larger. Take $r=1/(2B\max(|X|,|Y|))$.
This is inverse polynomial and all substitutes are distributions.

Put $M=pq+rCG$. It has the required marginals and satisfies
\eqref{eq:bob}, hence is nonnegative. Write $s=r/(1+r)$.
Direct substitution gives
\[
 sN_{ij}+(1-s)p_i(\beta_iD)_j
 -s C_{iy}q_j-(1-s)M_{ij}=s Z'_{ij}.
\]
This is precisely simulated minus real joint mass at Alice's
stopping comparison in Section~\ref{sec:protocol}. Bob's comparison
remains exact. At each surviving unmarked prefix, multiplying the
mass difference by the conditional refusal rule cannot increase
its absolute sum. The surviving prefix mass before round $t$
is at most $(1-s)^{t-1}$. Summing costs at most
$\frac12\sum_{i\in I_x,j\in J_y}|Z'_{ij}|$ in total variation,
which is negligible. No division by the probability of stopping
is needed.

There are $\ceil{\lambda/s}$ rounds, each with two directed
releases. The preparation circuit, fresh validation tables for
the full alphabets, and both simulators have polynomial size.
In the sampling argument of Section~\ref{sec:implementation},
a common denominator can be taken as the product of the
polynomially many denominators, still of polynomial bit length.
The resulting sampling, truncation and authentication losses
remain negligible. Composition uses the same OT assumption as
for the fixed case.
\end{proof}

\subsection{Two families with a common Boolean output}
Let $M$ now denote a zero-one output table of size $r\times m$.
Write $\overline M$ for its entrywise complement. We use two
elementary consequences of the criterion.

First, for any column $z$ of mass one, possibly signed, put
\[
 S_{\cdot,(y,b)}=b(e_y-z),\qquad
 R_{(x,a),\cdot}=(1-a)e_x^\top.
\]
Subtraction gives $Z_{(x,a),(y,b)}=b(2a-1)(Mz)_x$ in
\eqref{eq:approx}. On the attainable alphabets,
\[
 \|Z\|_F^2=m_1\sum_x|I_x|(Mz)_x^2\le 2m\|Mz\|_2^2 ,
\]
where $m_1$ counts columns attaining one.
Second, if $w^\top M=\one^\top-\xi^\top$ and
$\overline M d=\one$, take
$k_{(x,a)}=w_x a-1/r$ and $h_{(y,b)}=d_y(1-b)-1/m$.
Then $kC=-\xi^\top$, $Dh=0$, and
$kNh=-1+\sum_y\xi_y/m$, since $a(1-b)=0$ on the table.

Put $n=\lambda\ge1$. Use a single column $\star$ and columns
$u_i,u'_i,v_i,v'_i$ for $0\le i\le n$. Describe rows by their
supports. Include the following rows, choosing just one $F_j$.
\[
\begin{array}{ll}
 P_i=\{u_i,v_i\},\quad P'_i=\{u'_i,v'_i\},\quad
 L_i=\{u'_i,v_i\} & (0\le i\le n),\\
 T_i=\{u_i,u'_i,v_{i+1}\} & (0\le i<n),\\
 F_j=\{\star,v_j\}.&
\end{array}
\]
Each row has just one $v$-type column. Their column indicator
divided by $2n+1$ gives $d$ with $\overline M d=\one$.

\pa{Every fixed table is feasible but the family is infeasible}
Take $j=0$. Give $z$ value one at $\star$, $2^i$ at $u_i,u'_i$
and $-2^i$ at $v_i,v'_i$. This vector has mass one and $Mz=0$.
The exact decomposition proves the fixed criterion. On the other
hand, using row names also for their indicators,
\[
 \sum_{i=0}^n(P_i+P'_i)+F_0-P_0+
 \sum_{i<n}2^{-i-1}(T_i-P_{i+1}+P_i-L_i)
   =\one^\top-2^{-n}e_{u_n}^\top .
\]
The parenthesis is $2e_{u_i}^\top-e_{u_{i+1}}^\top$.
Take these bounded coefficients as $w$. The scores above have
polynomial norms and pairing $-1+2^{-n}/m$. Their centering
defects are negligible. Applying \eqref{eq:bounded} and multiplying
back by their norms would give a negligible pairing, a contradiction.

\pa{No fixed table is feasible but the family is feasible}
Take $j=n$ and include one more row $\{v_0\}$. Now $M$ is square
and invertible. In the homogeneous equations the pairs have opposite
values, the two $u$ values at each level coincide, and the next
level doubles them. The singleton sets the first level to zero,
and $F_n$ forces the star to zero. Hence $w^\top M=\one^\top$
is solvable and the fixed test fails with pairing $-1$.
Keep $z_\star=1$ and scale the other coordinates of the first
vector by $2^{-n}$. The vector is bounded and $Mz$ vanishes
except for $-2^{-n}$ at the singleton. This proves \eqref{eq:approx}.
For a fixed member the error cannot vanish with an independent
security parameter. Along the family it is negligible.

\section{Conclusion and Open Questions}

Local scores characterize full security for fixed rational tables.
Their quantitative form also handles growing deterministic tables,
where testing each member separately can fail in either direction.

Can one characterize growing randomized tables with arbitrarily
small positive reference marginals? For a fixed table, how closely
does the largest feasible scale in Lemma~\ref{lem:release} predict
the optimal round complexity among general protocols?

\appendix
\section{Formal verification}\label{sec:lean}
The companion Lean file \texttt{Fairness.lean} imports Mathlib.
Names below are in \texttt{Fairness8}. Tables have nonempty finite
input types, finite dependent label types, rational probability
masses with unit block sums and a positive uniform marginal at
each retained label. The equivalence uses rational scores, which
suffice by elimination.

\pa{Obstruction}
\texttt{Protocol.stable}, \texttt{Protocol.start},
\texttt{Protocol.chargeA} and \texttt{Protocol.chargeB} connect
ordered local state updates and silence continuations to the
stopping calculation. \texttt{Table.necessary\_bound} proves the
finite bound, with \texttt{Table.obstruction} and
\texttt{Table.necessary} giving its separation consequences.
The interface takes bounds on the honest test and stopping
experiments. The transfer of computational security to those bounds
is argued in Section~\ref{sec:lower}.

\pa{Construction}
\texttt{scores\_iff}, \texttt{release\_iff} and
\texttt{Table.certificate} give the algebraic criterion and release
laws. The second positive mass matrix is called $K$ in the code.
\texttt{Table.simulateA} and \texttt{Table.simulateB} check the two
adaptive observation orders. \texttt{Table.hybrid\_iff} is an
equivalence in the specified authenticated release family.
\texttt{Packet.hide}, \texttt{Packet.altered} and
\texttt{Packet.transfer} handle the packet comparison.
\texttt{Bits.trial} and \texttt{Bits.Calls.compile} give bounded
binary sampling for fixed rational laws.

\pa{Quantitative interface}
\texttt{Table.compile} produces release data and finite sampling
programs. For unit-interval tests, \texttt{Table.correct\_bits},
\texttt{Table.securityA} and \texttt{Table.securityB} give the
bounds in Section~\ref{sec:implementation} plus the sum of supplied
adjacent replacement advantages. The tag loss in the code is the
reciprocal of the tag alphabet size. Strategies and tests are
finite functions with fixed side information. The interpretation of
a probabilistic machine by fixing tapes and then averaging, circuit
realization, efficient composition from OT, asymptotic negligibility
and the comparison with the literature are separate arguments.
The numerical example has an independent exact arithmetic check.

\pa{Growing tables}
The file \texttt{Approximate.lean} imports \texttt{Fairness}. In
\texttt{Approximate}, \texttt{singular} applies the spectral theorem
to $CC^\top$ and, with $D^\top$ in place of $C$, to $D^\top D$.
\texttt{factor} applies the score bound for all Euclidean unit vectors
and nonnegative $P,\eta$. It constructs $S,R,Z$ with the exact
identity in~\eqref{eq:approx}. For $N$ of size $i\times j$,
the absolute entry bounds are $2ijP$ for $S,R$ and $ij\eta$ for
$Z$. \texttt{from\_scores} converts them to Frobenius bounds and
\texttt{to\_scores} proves the converse by Cauchy--Schwarz.

\texttt{center} derives the projected identity and zero block sums
from the marginal and reinsertion equations in \texttt{Blocks}.
\texttt{substitute} checks a perturbation of total mass zero under
the stated coordinate bound. \texttt{signed\_mass} computes the
residual at one release. \texttt{tv} sums the absolute discrepancy
over any finite number of rounds, given substochastic refusal
and output kernels and the geometric bound on surviving history
mass. \texttt{rounded\_loss} bounds the truncation error.

For the Boolean examples, \texttt{boolean\_cell} checks the residual
formula. In \texttt{Approximate.Vector}, \texttt{residual} and
\texttt{bounded\_column} give the column witnesses at every size.
\texttt{approximate\_rows} proves the telescoping identity.
\texttt{exact\_rows} and \texttt{injective} verify the recurrence and trivial
kernel after adding the singleton.

\pa{Uniform bounds and release}
\texttt{Six.quantize} and \texttt{Six.stop} apply the six stopping
comparisons to dyadic scores. The grid rounds down after translation
by one. The absolute error per coordinate is at most $2^{-\lambda}$.
\texttt{uniform} turns negligible error for every sequence of labels
into a common bound. \texttt{Six.necessity} assumes a polynomial
number of slots and negligible discrepancies for these labeled
honest and ideal score comparisons. It derives~\eqref{eq:bounded}.
The argument that computational security supplies those tests is
given in the text.

For polynomial dimensions, \texttt{Family.criterion} proves the
equivalence of the score condition, the Frobenius decomposition
and bounded rational factors with negligible maximum residual.
\texttt{competitor} rounds real coefficients inside an integer
box to a rational grid. \texttt{Family.recover} gives a polynomial
box and bounds the residual of every optimizer by comparison.
The uniform polynomial-time LP algorithm is invoked in the text.

\texttt{Six.Trial.frame} constructs the block data from the table
and a floor on the positive reference masses.
\texttt{Six.Trial.deterministic} supplies that floor for deterministic
marginals. \texttt{Frame.centered} verifies both substitute laws,
the joint marginals, nonnegativity and the two stopping comparisons.
\texttt{Family.schedule} gives polynomially many rounds and a
negligible entrywise error. \texttt{Family.Schedule.Refusal.bound}
handles arbitrary finite surviving histories and substochastic
continuations.

In \texttt{Six.Trial}, \texttt{rules} specializes the matrices
to the actual input blocks. \texttt{Rule.alice} applies the
recursion \texttt{Approximate.Strategy.play} to every history,
decision rule and bounded refusal test. The common marked and
terminal values cancel. The remaining test difference is bounded
by $|I||J|$ times the maximum projected residual, uniformly in
the number of rounds. \texttt{Rule.bob} gives equality of the
conditional backup kernels under every continuation.
\texttt{Result.bound} allows mixtures and either sign.
\texttt{construct} supplies these rules for the whole family.

\texttt{Approximate.Chain.loss} bounds the cost of a polynomial
sequence of replacements. Under security of the base experiment,
\texttt{Six.Trial.implement} requires one simulator per adversary,
admissible reductions at every chosen slot, and a terminal
comparison with the release experiments up to the stated packet,
sampling and truncation errors. It proves negligible advantage.
The construction and running time of these reductions, including
the malicious preparation circuit from OT, remain in the text.

\href{https://github.com/guyz/papers/tree/mpc-v4/2026/mpc/two-party-fairness}{Lean sources and verification guide}.

\end{document}